\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=0.96in,vmargin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{corollary}{Corollary}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Law}{Law}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ind}{\mathbf 1}

\title{The Freely Reordered Koml\'os Conjecture}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 4, 2026}

\begin{document}
\maketitle

\begin{abstract}
In an earlier paper, we resolved the Fixed Order Strong Koml\'os Conjecture in the negative. That proof and counterexamples motivated us to study the Freely Reordered version. In this paper, we resolve the Freely Reordered Koml\'os Conjecture in the affirmative. Every finite sequence of vectors in the Euclidean unit ball admits a permutation and a signing such that every signed prefix sum has \(\ell_\infty\)-norm at most \(10^9\), independently of the dimension and sequence length.
\end{abstract}

\noindent {\bf Use of AI}: The author made progress on several special cases of the conjecture using GPT 6 Astra and GPT 6.2 Astra and combined the ideas and generalized the proofs iteratively to achieve a constant bound. During this process, the author obtained several interesting proofs with incrementally better bounds: 738433, 241369, 239430, 9750, 4740, 4400, 1185, 748, 524, 434, 65 and better bounds. This paper presents a very simplified proof with \(10^9\) bound. Other papers with complex proofs and improved bounds are available on the author's homepage.

\section{Introduction}\label{sec:introduction}

\subsection{The conjecture and the main result}

Write \(\|x\|_\infty=\max_r|x_r|\) in positive dimension.
For a sequence of vectors in the Euclidean unit ball, ordinary
Koml\'os discrepancy minimizes \(\|\cdot\|_\infty\) of the final
signed sum over all signings. Fixed-order prefix discrepancy
minimizes, over signings, the maximum of \(\|\cdot\|_\infty\)
over all signed partial sums in the prescribed order. Freely
reordered prefix discrepancy minimizes the same quantity over
permutations as well as signings. We ask whether it is bounded
independently of the dimension and sequence length.

In an earlier paper \cite{Kintali}, we resolved the Fixed Order Strong Koml\'os Conjecture in the negative. That proof and counterexamples motivated us to study the version allowing the order to change.
In the \(m\)-th sequence of our family, where \(m\ge0\), each
normalized vector has \(s=2^m\) nonzero entries of magnitude
\(1/\sqrt{s}\). The prescribed order forces
prefix discrepancy at least \(\sqrt{s}/2\). For a freely chosen
order, place equal columns in consecutive pairs with opposite signs
and put the sole unpaired column last. Each prefix then has maximum
norm at most \(1/\sqrt{s}\), which is also the norm of the first
prefix under any signed ordering
\cite[Theorem~3.1 and Proposition~4.1]{Kintali}.

Hollom asked for a universal bound on this reordered quantity
\cite[Question~4.1]{Hollom}. We call this the
\emph{Freely Reordered Koml\'os Conjecture}, drawing on our
phrase “freely reordered prefix discrepancy”
\cite[Proposition~4.1]{Kintali}. The following theorem gives an
affirmative answer to this conjecture.

\begin{theorem}\label{thm:main}
Let \(a_1,\ldots,a_n\in\R^d\) satisfy \(\|a_i\|_2\le1\) for every \(i\).
There exist a permutation \(\pi\) of \(\{1,\ldots,n\}\) and signs
\(\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}\) such that
\[
  \max_{t=0,\ldots,n}
  \left\|\sum_{j=1}^t\varepsilon_j a_{\pi(j)}\right\|_\infty
  \le 10^9.
\]
The sum at \(t=0\) is zero.
\end{theorem}

\begin{samepage}
For a set system, the columns are the incidence vectors of its
elements. The theorem gives the Beck--Fiala square-root dependence
on the maximum element degree \cite{BeckFiala} along all prefixes
of one signed ordering of the ground set.

\begin{corollary}
Let \(k\) be a nonnegative integer, and let
\(a_1,\ldots,a_n\in\{0,1\}^d\) have at most \(k\) ones per column.
There is a permutation and a signing for which every signed
prefix sum has maximum norm at most \(10^9\sqrt{k}\).
\end{corollary}

\begin{proof}
If \(k=0\), all columns vanish. For \(k\ge1\), each column
satisfies \(\|a_i\|_2^2\le k\). Apply Theorem~\ref{thm:main} to
\(a_i/\sqrt{k}\). In the resulting order with the same signs,
each original prefix sum is \(\sqrt{k}\) times the corresponding
prefix sum for the normalized columns.
\end{proof}
\end{samepage}

\subsection{Related work}

\paragraph{Signed rearrangements and Steinitz bounds.}
Banaszczyk's signed rearrangement theorem gives
\(O(\sqrt{\log(2+d)})\) in the maximum norm, uniformly in the
sequence length \cite[Theorem~4.6(b)]{Banaszczyk}.
Theorem~\ref{thm:main} makes this bound independent of the
dimension as well. For a zero-sum sequence in the unit ball
of a \(d\)-dimensional normed space, the classical Steinitz problem
asks for an order with bounded unsigned prefixes. Grinberg and
Sevast'yanov give the bound \(d\) in arbitrary norms
\cite{GrinbergSevastyanov}. In the Euclidean norm, Dutta, Jha,
and Jiang give constructive bounds of
\(O(\sqrt d+d^{1/4}(\log(2+n))^{7/4})\) for prescribed-order
signed prefixes and for unsigned rearrangements of zero-sum
sequences in the Euclidean unit ball
\cite[Theorem~1.1 and Corollary~1.2]{DuttaJhaJiang}.
The Euclidean Steinitz--Bergstr\"om theorem gives \(O(\sqrt d)\)
for both problems \cite[Theorems~1.1 and~1.2]{EuclideanSteinitz}.
Hollom obtains a simultaneous bound for prescribed sequences
that controls all Euclidean prefix norms on the
\(O(\sqrt d)\) scale together with a constant maximum-norm
bound at the endpoint \cite[Theorem~1.1]{HollomSimultaneous}.
Niles-Weed, Sadovsky, and Shkrob obtain a constant prefix bound in
prescribed order by allowing a separate permutation of the coordinates
of each vector \cite[Theorem~1]{NilesWeedSadovskyShkrob}.

\paragraph{Endpoint discrepancy.}
The max-norm balancing problem appears in Spencer's work
\cite{SpencerMaxNorm}. Banaszczyk's Gaussian vector-balancing
theorem gives an \(O(\sqrt{\log(2+d)})\) endpoint bound
\cite{BanaszczykGaussian}, and the Gram--Schmidt walk gives a
constructive form of Gaussian vector balancing \cite{GramSchmidt}.
Bansal and Jiang improved the endpoint bound in terms of the
number of columns to \(\widetilde O((\log(2+n))^{1/4})\),
where the tilde hides factors polynomial in \(\log\log(3+n)\)
\cite[Theorem~1.2]{BansalJiang}. Ercan removed the iterated-logarithmic
factor \cite[Theorem~1.1]{Ercan}. Guo, Fang, and Lu obtained the
dimension-free bound \(3\sqrt{2\pi}\) using directional total
variation \cite[Theorem~1.1]{GuoFangLu}. Karingula and Lovett
gave an elementary proof \cite{KaringulaLovett}, and Akbas and Sra
lowered the endpoint bound below \(6.9013\)
\cite[Theorem~2.4]{AkbasSra}. Ercan obtained an endpoint bound
below \(6.84\) and constructed signing laws with joint convex-order
guarantees \cite[Theorem~1.1]{ErcanConvexOrder}. His terminal
inclusions apply to each prefix separately, with a signing chosen
for that prefix \cite[Theorem~19.19]{ErcanConvexOrder}.
Guo, Fang, and Lu also gave a deterministic
polynomial-time endpoint algorithm in the unit-cost real-RAM model
\cite[Theorem~1.1]{GuoFangLuAlgorithm}. For rational inputs, Li
gives a deterministic algorithm of polynomial bit complexity
\cite[Theorem~1.1]{LiFastSigning}, and Anand and Chen give a
randomized algorithm using \(\widetilde O(L_{\mathrm{in}}+n^\omega)\)
expected bit operations, where \(L_{\mathrm{in}}\) is the input
encoding length and \(\omega\) the matrix-multiplication exponent
\cite[Theorem~1.1]{AnandChen}.
For each input, the optimal reordered prefix discrepancy is at
least its ordinary discrepancy. The final prefix is a signed sum
of the entire input, and the possible final sums are independent
of the order. Kunisky constructs inputs whose ordinary discrepancy
approaches \(1+\sqrt2\), so any universal bound in
Theorem~\ref{thm:main} is at least \(1+\sqrt2\)
\cite[Theorem~1.1]{Kunisky}.

\paragraph{Prescribed-order and online prefix discrepancy.}
For a prescribed order, Banaszczyk's signing theorem gives
\(O(\sqrt{\log(2+d)+\log(2+n)})\) for the maximum-norm prefix
discrepancy \cite[Theorem~1.1]{PrefixDiscrepancy}.
Bansal, Jiang, Meka, Singla, and Sinha replace the \(\log n\) term
by \(\log\log n\) for large \(n\), with high probability under their
independent-noise hypotheses \cite[Theorem~1.2]{PrefixDiscrepancy}.
They also ask for an absolute bound for a prescribed order and
arbitrary unit-ball vectors \cite[Open Problem~6.1 in the full
version]{PrefixDiscrepancy}.
In a previous paper, our counterexamples give an \(\Omega(\sqrt{\log d})\)
fixed-order lower bound along a sequence of dimensions. Our
sparse binary examples can force fixed-order prefix discrepancy
linear in the maximum column degree
\cite[Theorem~3.1 and Corollary~3.2]{Kintali}.

In the online setting,
the order is prescribed and the signs are chosen as the vectors
arrive. For any input fixed in advance, Kulkarni, Reis, and Rothvoss
obtain \(O(\sqrt{\log(2+n)})\) prefix discrepancy with high
probability, and Aden-Ali attains this scale in \(O(dn)\) arithmetic
operations \cite{KulkarniReisRothvoss,AdenAli}.
Hmadi obtains constant online prefix discrepancy with polynomially
small failure probability for unit-ball inputs whose maximum entry
magnitude is at most a sufficiently small constant times
\((\log n)^{-1/2}(\log\log n)^{-1}\) for large \(n\)
\cite[Theorem~1.1]{Hmadi}. For any fixed
\(\eta>0\), Altschuler and Tikhomirov obtain \(O_\eta(\sqrt{k})\)
online prefix discrepancy with high probability for a fixed
sequence of columns in \([-1,1]^d\) of sparsity at most \(k\) when \(k\)
is at least a constant times
\((\log n)(\log\log n)^{2+\eta}\) and \(n\) is sufficiently
large \cite[Theorem~1.1]{AltschulerTikhomirov}.

\subsection{Proof strategy and contributions}

The main difficulty is to control all prefixes with one signing.
We choose an order in which each coefficient can be varied with
small corrections to later coefficients and bounded weighted
energy over the resulting prefix trajectory. These estimates
give enough overlap between a path law and its translates to
round all coefficients while preserving all prefix bounds.

\paragraph{Order selection and feedback.}
Section~\ref{sec:order} proves that a single order admits small
corrections to each unit coefficient supported on later columns,
with a uniform bound on the weighted energy of the resulting prefix
path. We first use a matrix Riccati equation to assign each
column a distribution of admissible times and construct causal
kernels for the feedback correction and the prefix state.
The selection step applies Bownik's paired selector theorem
\cite[Theorem~3.2 in arXiv v2]{Bownik} to positive operators whose
blocks jointly control the row and column Gram operators and a
mixed product in the feedback update. This joint control lets us
retain one time per column while bounding the corrected response.

\paragraph{A translation estimate for the entire path.}
Section~\ref{sec:path-law} constructs a path by resampling
along successive column directions. Each update preserves the
same product law for the state. For a coefficient shift, the
derivative of the log density of the entire path is the sum of
centered conditional scores. These scores are orthogonal in
\(L^2\), and a one-dimensional variance inequality bounds their
total squared norm by the path energy from Section~\ref{sec:order}.
Conditioning on all states lying in a cube preserves the
translation estimate up to an arbitrarily small error.
The bound controls translations of the joint law of the starting
point and all coefficients. This extends the use of directional
estimates for endpoint discrepancy \cite{GuoFangLu,AkbasSra}.
Smirnov and Vershynin use Fisher information to bound the expected
number of steps an online walk discards to remain confined
\cite[Theorem~1.1]{SmirnovVershynin}.

\paragraph{Rounding with auxiliary variables.}
Section~\ref{sec:rounding} extends Karingula and Lovett's splitting
argument \cite[Section~3]{KaringulaLovett} in the triangular form
used by Hollom \cite[Lemma~3.2]{HollomSimultaneous}.
The auxiliary variables record the starting point and encode a
bound on the feedback corrections. Rounding preserves their zero
means and represents the sign vector through the mean of a law
supported on the original constraint set. By convexity, all the
prefix bounds pass to that mean. Subsection~\ref{sec:conclusion}
completes the proof of Theorem~\ref{thm:main}.

\paragraph{Notation and normalization.}
Unsubscripted vector norms are Hilbert space norms, and
unsubscripted operator norms are the associated operator norms.
We use \(*\) for the adjoint, \(\preceq\) for the positive-semidefinite
order, and \(\|\cdot\|_{\HS}\) for the Hilbert--Schmidt norm.
The empty sequence and the zero-dimensional case have prefix
discrepancy zero. We therefore assume \(n,d\ge1\).

It suffices to prove the theorem for unit columns. Lift each \(a_i\)
to the Euclidean unit vector \((a_i,\sqrt{1-\|a_i\|_2^2})\).
In the same signed order, the original prefixes are projections of
the lifted prefixes onto the first \(d\) coordinates, a contraction
in the maximum norm.

\pagebreak[3]
\begin{samepage}
\section{An order with bounded path energy}\label{sec:order}

For each unit column \(a_i=(a_{1i},\ldots,a_{di})^*\), set
\[
 C_i=a_ia_i^*,\qquad
 M_i=C_i+\operatorname{diag}(a_{1i}^2,\ldots,a_{di}^2).
\]
For a given column order and coefficients \(c\in\R^n\), write
\[
 H_0(c)=0,\qquad H_j(c)=\sum_{k=1}^j a_k c_k .
\]
Column indices in these expressions refer to positions in the given order.

\begin{lemma}[Feedback and path energies]\label{lem:energy}
The columns can be ordered so that there is a strictly lower
triangular matrix \(N\) for which, with \(L=I+N\), every coordinate
vector \(e_i\) satisfies
\begin{equation}
 \|Ne_i\|^2<10^{-6},\qquad
 \sum_{j=1}^n H_j(Le_i)^*M_j H_j(Le_i)<2\cdot10^{13}.
 \label{eq:energy}
\end{equation}
\end{lemma}
\end{samepage}

\subsection{The continuous schedule and its causal kernels}\label{sec:continuous}

Fix \(\kappa=10^{-9}\), \(\alpha=\kappa^2/9\), and
\(\widehat\kappa=2\kappa\), and set \(E_i=\alpha M_i\).
For a positive-definite matrix \(P\), define
\(\ell_i(P)=\tr(PC_i+P^{-1}E_i)\).
We construct nonnegative densities \(\rho_i\) on \([0,n]\), each of
mass one, with \(\sum_i\rho_i=1\) almost everywhere. We also construct
an absolutely continuous positive-definite matrix \(Q\) on \([0,n]\)
such that, for \(C=\sum_i\rho_i C_i\) and \(E=\sum_i\rho_i E_i\),
\begin{equation}
\begin{gathered}
 Q'=QCQ-E\quad\text{a.e.},\qquad Q(n)=\sqrt\alpha I,\\
 \ell_i(Q(t))\le\widehat\kappa
 \quad\text{for }\rho_i(t)\,dt\text{-almost every }t .
\end{gathered}
\label{eq:schedule}
\end{equation}
A time \(t\) is admissible for column \(i\) if
\(\ell_i(Q(t))\le\widehat\kappa\). Write \(\mu_i(dt)=\rho_i(t)\,dt\)
and let \(\mu\) be the measure on the disjoint union of the labeled
time intervals with \(d\mu(i,t)=\mu_i(dt)\).

Construct the schedule in reverse time \(s\), starting at
\(P(0)=\sqrt\alpha I\) and remaining masses \(r_i(0)=1\).
While the set \(R=\{i:r_i>0\}\) is fixed, use the potential
\[
 \Phi_R(P)=\sum_{i\in R}(\widehat\kappa-\ell_i(P))^{-1}.
\]
The domain of this potential consists of positive-definite \(P\) with
\(\ell_i(P)<\widehat\kappa\) for \(i\in R\). Initially
\(\ell_i(P(0))=3\sqrt\alpha=\kappa\), since \(\tr C_i=1\) and
\(\tr M_i=2\). Define
\(p_i=(\widehat\kappa-\ell_i(P))^{-2}/Z_R\) on \(R\) and
\(p_i=0\) off \(R\), where \(Z_R=\sum_{i\in R}(\widehat\kappa-\ell_i(P))^{-2}\).
Solve \(r_i'=-p_i\) together with
\[
 P'=\sum_i p_i(E_i-PC_iP)=-\frac{P(\nabla\Phi_R)P}{Z_R}.
\]
Here \(\nabla\ell_i=C_i-P^{-1}E_iP^{-1}\) in the trace inner product.
The expression for \(P'\) follows by differentiating \(\Phi_R\).
Consequently
\[
 \frac{d}{ds}\Phi_R(P)
   =-Z_R^{-1}\|P^{1/2}(\nabla\Phi_R)P^{1/2}\|_{\HS}^2\le0 .
\]
The potential can only decrease when exhausted columns are deleted.
Since \(\Phi_{\{1,\ldots,n\}}(P(0))=n/\kappa\), each active gap
\(\widehat\kappa-\ell_i(P)\) is at least \(\kappa/n\).
Since \(0\preceq E_i\preceq2\alpha I\) and \(0\preceq C_i\preceq I\),
\[
 P'\preceq2\alpha I,\qquad
 (P^{-1})'=\sum_i p_i(C_i-P^{-1}E_iP^{-1})\preceq I .
\]
Integrating these
inequalities bounds \(P\) and \(P^{-1}\) up to time \(n\).
These bounds and the active gaps keep \(P\) in a compact subset of
the domain for fixed \(R\), so the smooth equation continues until
a remaining mass reaches zero or \(s=n\). At each exhaustion time,
delete all indices with zero remaining mass and restart at the
same matrix \(P\). There are at most \(n\) such events. As long as
some mass remains, \(\sum_i p_i=1\), so \(\sum_i r_i(s)=n-s\).
Thus every column uses exactly one unit of mass by \(s=n\).
Reversing time gives \(Q(t)=P(n-t)\) and \(\rho_i(t)=p_i(n-t)\).
The equation for \(P'\) gives the first line of \eqref{eq:schedule},
and the active gap gives the second.

\paragraph{Causal kernels.}
Let \(U(t,s)\) be the evolution operator of \(x'=-C(t)Q(t)x\) for \(s\le t\).
The coefficient is bounded and measurable, so
\(U(t,s)=U(t,0)U(s,0)^{-1}\) is jointly continuous.
For a mark \(q=(j,t)\), define
\(\mathcal D_q x=(a_j^*Q(t)x,E_j^{1/2}x)\in\R^{1+d}\).
Along a homogeneous trajectory,
\[
 (x^*Qx)'=-x^*(QCQ+E)x
          =-\sum_j\rho_j(t)\|\mathcal D_{(j,t)}x\|^2 .
\]
In the Hilbert space
\(\mathcal H=L^2(\mu;\R^{1+d})\oplus\R^d\), define
\[
 Z_s h=\bigl(q\mapsto \ind_{s<t}\mathcal D_q U(t,s)h,\
                   Q(n)^{1/2}U(n,s)h\bigr).
\]
The first component is taken to be zero for \(t\le s\).
Integrating the energy identity gives \(Z_s^*Z_s=Q(s)\).
For \(s\le t\), on the times after \(t\) and in the terminal
component, \(Z_s h\) agrees with \(Z_tU(t,s)h\). The earlier times
contribute nothing to the inner product with \(Z_t k\). It follows
that \(Z_t^*Z_s=Q(t)U(t,s)\). The maps \(s\mapsto Z_s\) are continuous
in Hilbert--Schmidt norm by dominated convergence, using the joint
continuity of \(U\) and nonatomicity in time.

For \(p=(i,s)\) take
\[
 v_p=Z_s a_i,\qquad W_p=Z_s Q(s)^{-1}E_i^{1/2}.
\]
The identity \(Z_s^*Z_s=Q(s)\) gives
\[
 \|v_p\|^2+\|W_p\|_{\HS}^2
   =a_i^*Q(s)a_i+\tr(Q(s)^{-1}E_i)=\ell_i(Q(s)).
\]
This is at most \(\widehat\kappa\) at admissible times.
For a source \(p=(i,s)\) and target \(q=(j,t)\), use the kernels
\begin{equation}
 K(q,p)=\ind_{s<t}v_q^*v_p,\qquad O(q,p)=\ind_{s<t}W_q^*v_p .
 \label{eq:kernels}
\end{equation}
When \(s<t\) these are \(a_j^*Q(t)U(t,s)a_i\) and
\(E_j^{1/2}U(t,s)a_i\), respectively. For the measure \(\mu\) let
\(K_\mu,O_\mu\) be the corresponding integral operators and set
\(G_\mu=\binom{K_\mu}{O_\mu}\).

For \((g,h)\in L^2(\mu;\R\oplus\R^d)\), let
\[
 B(g,h)=\int\bigl(v_pg(p)+W_ph(p)\bigr)\,d\mu(p).
\]
Variation of constants and Fubini's theorem identify this with
\((q\mapsto\mathcal D_q x(t),Q(n)^{1/2}x(n))\), where \(x(0)=0\) and
\[
 x'=-CQx+
    \sum_i\rho_i(t)\bigl[a_i g(i,t)+Q(t)^{-1}E_i^{1/2}h(i,t)\bigr].
\]
The forcing is integrable by Cauchy--Schwarz since \(\mu\) is finite
and the matrix coefficients are bounded. Write
\((\mathcal D x)(i,t)=\mathcal D_{(i,t)}x(t)\).
In the derivative of \(x^*Qx\), the forcing contributes
\[
 2\sum_i\rho_i(t)
   \bigl\langle(\mathcal D x)(i,t),(g(i,t),h(i,t))\bigr\rangle .
\]
Integrating the energy identity from \(0\) to \(n\) gives
\[
 \|B(g,h)\|^2=
 \|\mathcal D x\|^2+\|Q(n)^{1/2}x(n)\|^2
 =2\langle\mathcal D x,(g,h)\rangle_{L^2(\mu)}
 \le 2\|B(g,h)\|\,\|(g,h)\|.
\]
Therefore \(\|B\|\le2\), giving both
\begin{equation}
 \left\|\int(v_pv_p^*+W_pW_p^*)\,d\mu(p)\right\|
       =\|BB^*\|\le4,\qquad \|G_\mu\|\le2 .
 \label{eq:covariance}
\end{equation}
For the second bound, restrict \(B\) to \(h=0\) and project away
its terminal coordinate. With the scalar and vector parts written
separately, this is exactly \(G_\mu\).

\subsection{Selecting one time per column}\label{sec:selection}

Let \(\nu\) have \(m\) atomic representatives of mass \(1/m\)
per column, all at admissible times. Write \(\Gamma=\mu\oplus\nu\)
for the measure on the disjoint continuous and atomic copies.
The kernels \eqref{eq:kernels} compare the actual times of the marks
on either copy. In this subsection \(K,O\) denote the corresponding
integral operators against \(\Gamma\), with scalar input space
\(\mathcal X=L^2(\Gamma)\) and combined output space
\(\mathcal Y=\mathcal X\oplus L^2(\Gamma;\R^d)\). Define
\[
 G=\binom K O,\qquad J=(-I)\oplus I\ \text{on }\mathcal X,
 \qquad A_\Gamma=\int(v_pv_p^*+W_pW_p^*)\,d\Gamma(p).
\]
Whenever \(I+JK\) is invertible, set
\[
 T=G(I+JK)^{-1},\qquad R=K(I+JK)^{-1}.
\]
The scalar component of \(T\) is \(R\), so \(\|R\|\le\|T\|\).

For an atom \(p\) of mass \(w_p\), write
\(e_p=w_p^{-1/2}\ind_{\{p\}}\) in \(\mathcal X\).
Let \(E_p^{\rm at}:\R^{1+d}\to\mathcal Y\) be the isometry that
places \(w_p^{-1/2}u\) at \(p\) and zero elsewhere.
Then
\begin{equation}
 \|Ge_p\|,\ \|(E_p^{\rm at})^*G\|_{\HS}
 \le\sqrt{w_p\|A_\Gamma\|\widehat\kappa}.
 \label{eq:atomic-bounds}
\end{equation}
Indeed the squared column norm is \(w_p\) times the integral of
\(|v_q^*v_p|^2+\|W_q^*v_p\|^2\) over marks \(q\) later than \(p\).
The integral is the quadratic form at \(v_p\) of a positive
operator bounded above by \(A_\Gamma\).
For the squared Hilbert--Schmidt norm of the row block,
integrate \(|v_p^*v_q|^2+\|W_p^*v_q\|^2\) over earlier marks
and multiply by \(w_p\). This is the sum of quadratic forms at
\(v_p\) and at the columns of \(W_p\), for the operator obtained
by integrating \(v_qv_q^*\) over those marks. That operator is
also bounded above by \(A_\Gamma\). Both estimates now follow
from the bound on \(\|v_p\|^2+\|W_p\|_{\HS}^2\).

The identities \(T(I+JK)=G\) and \((I+JK)^{-1}=I-JR\) give
\[
 T=G-TJK,\qquad T=G(I-JR).
\]
The first formula controls columns and the second controls rows,
giving
\begin{equation}
 \|Te_p\|,\ \|(E_p^{\rm at})^*T\|_{\HS}
 \le(1+\|T\|)\sqrt{w_p\|A_\Gamma\|\widehat\kappa}.
 \label{eq:response-atomic-bounds}
\end{equation}
For the column, use \(\|Ke_p\|\le\|Ge_p\|\). For the row block,
use \(\|I-JR\|\le1+\|T\|\).

\begin{lemma}\label{lem:selection}
There are pairwise distinct admissible times, one for each column,
such that, for their counting measure \(\nu\) and the mixed measure
\(\Gamma=\mu\oplus\nu\), the operator \(I+JK\) is invertible and
\begin{equation}
 \|T\|<6,\qquad \|A_\Gamma\|<9.
 \label{eq:selected}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Initialization.}
For each \(i\), let \(F_i(t)=\mu_i([0,t])\) and let
\(q_i(u)=\inf\{t:F_i(t)\ge u\}\) for \(0<u<1\).
This quantile map sends Lebesgue measure on \((0,1)\) to \(\mu_i\).
Since \(F_i\) is continuous, \(F_i(q_i(u))=u\), so the map also
identifies the corresponding \(L^2\) spaces isometrically.
Partition each quantile interval into \(M=2^k\) cells of length
\(1/M\). In each cell choose a quantile whose time is admissible,
belongs to \((0,n)\), and is distinct from the times already chosen.
This is possible because admissibility holds almost everywhere
and \(\mu_i\) is nonatomic. Each representative quantile differs
from every quantile in its cell by at most \(1/M\). Monotonicity of
\(q_i\) implies continuity almost everywhere, so the corresponding
representative times converge to \(q_i(u)\) for almost every \(u\).

Represent the atomic spaces by functions constant on the cells in
a second copy of quantile space. This is an isometry because each
atom and its cell have the same mass. Use the original times on
the first copy and the representative times on the second copy
in \eqref{eq:kernels}. These lifted integral operators agree with
the prescribed operators on the embedded spaces and vanish on
their input orthogonal complement, since the integral against a
cell-constant kernel depends only on cell averages. In the limit,
pairs of quantiles with equal times have product measure zero.
Continuity and boundedness of the features therefore give, by
dominated convergence, convergence in Hilbert--Schmidt norm of
each block of the lifted \(K,O\) to its continuous counterpart.
The atomic covariance converges in trace norm to the continuous
covariance by the same approximation. The integrand
\(v_pv_p^*+W_pW_p^*\) is continuous in trace norm and bounded for
each column on the compact time interval.

Write \(K_\infty,G_\infty\) for the limiting doubled operators.
Each acts on the sum of the two inputs and duplicates its output,
so \(\|G_\infty\|=2\|G_\mu\|\le4\). The sign operator \(J\)
negates the first copy and preserves the second. Thus
\((JK_\infty)^2=0\) and \(G_\infty J K_\infty=0\).
Thus \((I+JK_\infty)^{-1}=I-JK_\infty\) and
\(G_\infty(I+JK_\infty)^{-1}=G_\infty\).
By continuity of inversion in operator norm, the lifted
\(I+JK\) are invertible for all large \(M\), and the lifted
responses converge to \(G_\infty\). The lifted \(I+JK\) preserves
the embedded scalar space and is the identity on its orthogonal
complement, so invertibility also holds on the original mixed
space. By \eqref{eq:covariance} and covariance convergence we
can choose \(M\) large enough that
\[
 \|T\|\le4.01,\qquad \|A_\Gamma\|\le8.01 .
\]

\emph{One halving.}
Suppose \(\|T\|\le6\) and \(\|A_\Gamma\|\le9\). Fix a pairing
of the representatives within each column. For a choice of one
per pair, double the mass of each retained atom. Let \(D\) act
as the identity on the continuous input copy and as \(\sqrt2\)
times the projection onto the retained atomic slots on the other
copy. Define \(D_{\rm out}\) in the same way on both components
of \(\mathcal Y\). In normalized coordinates each atomic slot
contributes a square-root mass factor, whether it is a source
or a target. Thus the new operators, extended by zero on discarded
slots, are \(K_{\rm new}=DKD\) and \(G_{\rm new}=D_{\rm out}GD\).
Set \(\Delta=D^2-I\). On the continuous copy \(\Delta=0\).
On the atomic copy its entries \(\delta_p\) equal \(1\) at retained
atoms and \(-1\) at discarded atoms. In particular \(\|\Delta\|\le1\)
and \(DJD=J+\Delta\).

We use Bownik's paired selector theorem
\cite[Theorem~3.2 in arXiv v2]{Bownik} in the following form.
Suppose positive operators of trace at most \(\eta\) are indexed
by a finite set partitioned into pairs, and their sum \(A\) has
norm at most \(L_*>0\). One can select one per pair so that the
sum of selected operators minus the sum of discarded operators
has norm at most \(4\sqrt{L_*\eta}+2\eta\).
Indeed, after scaling by \(1/L_*\), the total is bounded above by
the identity. The theorem bounds the deviation of the selected
sum from half the total by \(2\sqrt{\eta/L_*}+\eta/L_*\) in that
normalization. Multiplying by \(2L_*\) gives the stated bound.
Real spaces may be complexified without changing norms or traces.

For each atomic representative \(p\), use the positive operator
\[
 w_p(v_pv_p^*+W_pW_p^*)\ \oplus\ F_pF_p^*,\qquad
 F_p:\R^{1+d}\longrightarrow\mathcal Y\oplus\mathcal X,\qquad
 F_p u=(u_0Te_p,\ T^*E_p^{\rm at}u).
\]
Here \(u_0\) is the scalar coordinate of \(u\). The
two diagonal blocks of \(F_pF_p^*\) are
\((Te_p)(Te_p)^*\) and \(T^*E_p^{\rm at}(E_p^{\rm at})^*T\).
Its upper-right block is \(Te_pe_p^*R\), since the scalar
coordinate of \((E_p^{\rm at})^*T\) is \(e_p^*R\).
The combined map sends \((u_p)_p\) to
\((T\sum_p (u_p)_0 e_p,T^*\sum_p E_p^{\rm at}u_p)\).
Orthogonality of the atomic slots in each space gives a squared
operator norm at most \(2\|T\|^2\). This bounds the norm of
\(\sum_p F_pF_p^*\). The sum of the weighted feature covariance
terms is bounded above by \(A_\Gamma\). Since the two sums act
on separate summands, the total operator has norm at most \(72\).
The trace of each operator is
\(w_p(\|v_p\|^2+\|W_p\|_{\HS}^2)+\|Te_p\|^2+
\|(E_p^{\rm at})^*T\|_{\HS}^2\).
By \eqref{eq:response-atomic-bounds} and \(w_p=1/m\), it is at most
\[
 \frac{[1+2(1+6)^2\cdot9]\widehat\kappa}{m}
 =\frac{883\widehat\kappa}{m}.
\]
The operators have finite rank, so the selector can be applied
on the finite-dimensional span of their ranges.

Bownik's theorem gives a choice with signed sum of norm at most
\(e_m=4\sqrt{72\cdot883\,\widehat\kappa/m}+1766\widehat\kappa/m\).
The covariance block is the change in \(A_\Gamma\) under the new
weights, because the mass of atom \(p\) changes by \(\delta_p w_p\).
In particular, \(\|A_{\Gamma_{\rm new}}-A_\Gamma\|\le e_m\).
The other blocks use
\(\Delta=\sum_p\delta_p e_pe_p^*\) and
\(D_{\rm out}^2-I=\sum_p\delta_p E_p^{\rm at}(E_p^{\rm at})^*\).
Taking their norms gives
\[
 \max\bigl\{\|T\Delta T^*\|,\ \|T^*(D_{\rm out}^2-I)T\|,\
             \|T\Delta R\|\bigr\}\le e_m .
\]
The first two bounds and \(\|D\|^2\le2\) give
\[
 \|D_{\rm out}TD\|^2
 =\|DT^*D_{\rm out}^2TD\|
 \le\|DT^*TD\|+2e_m
 =\|TD^2T^*\|+2e_m\le\|T\|^2+3e_m .
\]

The scalar component of \(T\Delta R\) is \(R\Delta R\), so
\(\|(\Delta R)^2\|\le e_m\).
For \(e_m<1\), the identity
\((I+\Delta R)^{-1}=(I-\Delta R)(I-(\Delta R)^2)^{-1}\)
and a Neumann series give
\[
 \|(I+\Delta R)^{-1}\|\le\frac{1+\|T\|}{1-e_m}.
\]
The exact update for the corrected response is
\begin{equation}
 T_{\rm new}=D_{\rm out}\,T(I+\Delta R)^{-1}D .
 \label{eq:response-update}
\end{equation}
To verify this, factor
\(I+DJDK=(I+\Delta R)(I+JK)\), which is invertible.
To solve \((I+JDKD)f=b\), first solve \((I+DJDK)g=Db\)
and set \(f=b-JDKg\). Then \(Df=g\), so \(f\) solves the
desired equation. Conversely every solution must have \(Df=g\),
which gives uniqueness. Applying \(G_{\rm new}\) to \(f\)
gives \(D_{\rm out}Gg\), yielding \eqref{eq:response-update}.
The operator \(I+JK_{\rm new}\) preserves the new mixed space and
is the identity on its discarded orthogonal complement, so the
formula restricts to the desired operators. Using
\(T(I+\Delta R)^{-1}=T-T\Delta R(I+\Delta R)^{-1}\)
and the compression estimate gives
\[
 \|T_{\rm new}\|\le
 \sqrt{\|T\|^2+3e_m}+\frac{14e_m}{1-e_m}.
\]

\emph{Iteration.}
Since \(\widehat\kappa=2\cdot10^{-9}\),
\(\sqrt{72\cdot883\,\widehat\kappa}<0.012\) and
\(1766\widehat\kappa<0.002\). As \(1/m\le1/\sqrt m\),
we get \(e_m\le0.05/\sqrt m\). Thus \(e_m<0.05\) for \(m\ge2\)
and the sum over all halving steps is at most
\(0.05/(\sqrt2-1)<1/8\). The covariance norm stays below
\(8.01+1/8<9\).
For \(x=\max(4,\|T\|)\), the bound
\(\sqrt{x^2+3e_m}\le x+3e_m/8\) shows that one step increases
\(\max(4,\|T\|)\) by at most
\((3/8+14/0.95)e_m<15.2e_m\). Its value therefore stays below
\(4.01+15.2/8<6\).
Both bounds hold until one time remains for each column.
\end{proof}

\subsection{The energy estimate in the selected order}\label{sec:corrections}

\begin{proof}[Proof of Lemma~\ref{lem:energy}]
Use the times from Lemma~\ref{lem:selection}. Order the columns
by increasing selected time and relabel them so that column \(i\)
has time \(t_i\).
Let \(S:\R^n\to L^2(\Gamma)\) insert a vector on the atomic copy
and set it to zero on the continuous copy. Since each atom now has
mass one, \(S\) is an isometry.

For an input \(w\in\R^n\), let the state \(x\) start at zero and
stay constant between selected times. At \(t_i\), update it by
\begin{equation}
 x(t_i^+)=x(t_i^-)+a_i\bigl[w_i-a_i^*Q(t_i)x(t_i^-)\bigr].
 \label{eq:update}
\end{equation}
On both copies of the marks, write
\(y(i,t)=a_i^*Q(t)x(t^-)\) and \(z(i,t)=E_i^{1/2}x(t^-)\).
These are square-integrable because the instance is finite and
\(Q\) is bounded. Set \(f=Sw-Jy\). On the continuous copy
the term \(\sum_i\rho_i(t)a_i f(i,t)=C(t)Q(t)x(t^-)\)
cancels the drift \(-C(t)Q(t)x(t)\) almost everywhere. On the
atomic copy an impulse at \(t_i\) adds
\(a_i f(i,t_i)=a_i(w_i-y(i,t_i))\), exactly the jump in
\eqref{eq:update}. Thus variation of constants, with the strict
time comparison for the left limit, gives
\[
 x(t^-)=\int_{s<t}U(t,s)a_i f(i,s)\,d\Gamma(i,s),
 \qquad \binom y z=Gf .
\]
Since \(y=Kf\), we have \((I+JK)f=Sw\), and thus
\[
 \binom y z=TSw .
\]
For \(w=e_i\), the atomic bound \eqref{eq:response-atomic-bounds}
with unit mass gives
\[
 \|y\|^2+\|z\|^2\le 49\cdot9\,\widehat\kappa<10^{-6}.
\]

The coefficient vector in \eqref{eq:update} is
\(c=w-S^*y=(I-S^*RS)w\), where \(R\) is the scalar component
of \(T\). Set \(N=-S^*RS\). The pre-step state at \(t_j\) depends
only on \(w_1,\ldots,w_{j-1}\), so the map \(w\mapsto-S^*y\)
has a strictly lower triangular matrix. For \(w=e_i\), the bound
on \(y\) gives \(\|Ne_i\|^2<10^{-6}\), since \(\|S^*y\|\le\|y\|\).
Adding the jumps before \(t_j\) gives \(x(t_j^-)=H_{j-1}(c)\).
Hence the observer at the \(j\)-th atom is \(E_j^{1/2}H_{j-1}(c)\).
The atoms have unit mass, so
\[
 \alpha\sum_j H_{j-1}(c)^*M_j H_{j-1}(c)\le\|z\|^2<10^{-6}.
\]
To pass to the post-step states, use
\[
 \|M_j^{1/2}H_j(c)\|^2
 \le 2\|M_j^{1/2}H_{j-1}(c)\|^2+2c_j^2 a_j^*M_j a_j
 \le 2\|M_j^{1/2}H_{j-1}(c)\|^2+4c_j^2 .
\]
Here \(M_j\preceq2I\) and \(\|a_j\|_2=1\).
Since \(N\) is strictly lower triangular,
\(\|c\|^2=\|e_i+Ne_i\|^2=1+\|Ne_i\|^2\). Summing gives
\[
 \sum_j H_j(c)^*M_j H_j(c)
 <\frac{2\cdot10^{-6}}{\alpha}+4(1+10^{-6})
 <2\cdot10^{13},
\]
where \(\alpha=10^{-18}/9\).
\end{proof}

\begin{samepage}
\section{Bounded paths by line resampling}\label{sec:path-law}

The estimate below converts the weighted energy of
Lemma~\ref{lem:energy} into a translation bound for the entire path.
For a law \(P\) and a vector \(v\), let \(P+v\) denote its translate
by \(v\), that is, the law of \(X+v\) when \(X\) has law \(P\).
We write \(\TV(P,Q)=\sup_A|P(A)-Q(A)|\) for the total
variation distance, which equals half the \(L^1\) distance when
the laws have densities with respect to a common measure.
Write \(\partial_v f(x)=\left.\frac{d}{dt}f(x+tv)\right|_{t=0}\).

\begin{lemma}[Translations of a confined path law]\label{lem:path-law}
Fix an order of the unit columns \(a_1,\ldots,a_n\in\R^d\)
and let \(B>0\). For each \(\eta>0\) there is a law \(P\) on
\(\R^d\times\R^n\) with an even density supported on the compact set
\[
 A=\{(x_0,s):x_0+H_j(s)\in[-B,B]^d\text{ for }0\le j\le n\}.
\]
For every \(c\in\R^n\), this law satisfies
\begin{equation}
 \TV(P,P+(0,c))
 \le \frac{\pi}{B}
       \left(\sum_{j=1}^n H_j(c)^*M_j H_j(c)\right)^{1/2}+\eta .
 \label{eq:path-tv}
\end{equation}
\end{lemma}
\end{samepage}

\begin{proof}
\emph{The one-dimensional density.}
Set \(\lambda=\pi^2/B^2\) and define
\(V(x)=-4\log\cos(\pi x/(2B))\) on \((-B,B)\).
For \(0<\delta<B\), put \(b_\delta=B-\delta\). Take \(V_\delta=V\)
on \([-b_\delta,b_\delta]\) and use
\[
 V_\delta(x)=V(b_\delta)+V'(b_\delta)(|x|-b_\delta)
              +\frac{\lambda}{2}(|x|-b_\delta)^2
 \qquad (|x|>b_\delta).
\]
The values and first derivatives match at the joins. Thus
\(V_\delta\) is even and continuously differentiable, and its
derivative is Lipschitz for fixed \(\delta\).
For \(|x|<b_\delta\), we have
\(V_\delta''(x)=\lambda\sec^2(\pi x/(2B))\), and on
the two rays \(V_\delta''=\lambda\). In particular,
\(V_\delta''\ge\lambda\) almost everywhere. Integrating this
inequality from \(0\), where \(V_\delta(0)=V_\delta'(0)=0\),
gives \(V_\delta(x)\ge\lambda x^2/2\).

Let \(\phi_\delta=Z_\delta^{-1}e^{-V_\delta}\), where
\(Z_\delta=\int_\R e^{-V_\delta(x)}\,dx\).
On \((-B,B)\) we have \(V_\delta\le V\), since their values and
slopes agree at the joins and \(V''\ge\lambda\). The normalizing
integral is therefore at least
\(\int_{-B}^B\cos^4(\pi x/(2B))\,dx=3B/4\).
On the central interval \((V_\delta'')^2e^{-V_\delta}=\lambda^2\).
Outside it \(V_\delta''=\lambda\) almost everywhere. Thus
\begin{equation}
 \E_{\phi_\delta}\big[(V_\delta'')^2\big]
 \le \frac{2B\lambda^2}{3B/4}+\lambda^2
 <4\lambda^2 .
 \label{eq:curvature}
\end{equation}
For \(|x|\ge B\), the potential is at least \(V(b_\delta)\),
which tends to infinity as \(\delta\) decreases to zero. The
bound \(\phi_\delta(x)\le (4/(3B))e^{-\lambda x^2/2}\) gives an
integrable majorant, so the \(\phi_\delta\)-mass outside
\([-B,B]\) tends to zero by dominated convergence.

\emph{Line resampling.}
Let \(F(x)=\sum_{r=1}^d V_\delta(x_r)\) and
\(\varphi(x)=Z_\delta^{-d}e^{-F(x)}\). Draw \(X_0\) with
density \(\varphi\). At step \(j\), given the past and writing
\(x=X_{j-1}\), draw a scalar step \(\xi_j\) with density
\[
 t\longmapsto\frac{\varphi(x+t a_j)}{Z_j(x)},\qquad
 Z_j(x)=\int_\R\varphi(x+t a_j)\,dt,
\]
and set \(X_j=x+a_j\xi_j\). A change of integration variable
shows that \(Z_j\) is constant along lines parallel to \(a_j\).
In the orthogonal coordinates
\(x=b+t a_j\), with \(b\in a_j^\perp\), the marginal density of
\(b\) under \(\varphi\) is \(Z_j(b)\), since the coordinates are
orthogonal and \(a_j\) is a unit vector. The update leaves \(b\)
fixed and redraws the line coordinate from its conditional
density \(\varphi(b+t a_j)/Z_j(b)\). Thus the update preserves
\(\varphi\), and each \(X_j\) has this density by induction.

For variables \((x_0,s)\) write \(x_j=x_0+H_j(s)\). The joint
density of \((X_0,\xi)\), with \(\xi=(\xi_1,\ldots,\xi_n)\), is
\begin{equation}
 p_\delta(x_0,s)=\varphi(x_0)\prod_{j=1}^n
           \frac{\varphi(x_j)}{Z_j(x_{j-1})}.
 \label{eq:joint-density}
\end{equation}
All \(Z_j\) are finite, positive, and continuously differentiable.
Indeed, uniformly for \(x\) in a compact set, the integrand and its
first derivatives in \(x\) are bounded by a constant times
\((1+|t|)e^{-\lambda t^2/4}\). This follows from
\(\|x+t a_j\|^2\ge t^2/2-\|x\|^2\) and the at-most-linear
growth of \(V_\delta'\). Thus \(p_\delta\) is positive and
continuously differentiable. It is even, since \(\varphi\)
is even and the substitution \(t\mapsto-t\) gives \(Z_j(-x)=Z_j(x)\).

\emph{The directional derivative and its variance.}
Fix \(c\) and put \(h_j=H_j(c)\). Replacing \(s\) by
\(s+\theta c\) leaves \(x_0\) fixed and replaces the \(j\)-th factor in
\eqref{eq:joint-density} by
\[
 \frac{\varphi(x_j+\theta h_j)}{Z_j(x_{j-1}+\theta h_j)}.
\]
The denominator can use \(h_j\) because \(h_j-h_{j-1}=a_jc_j\)
and \(Z_j\) is invariant along \(a_j\). With
\(\mathcal F_j=\sigma(X_0,\ldots,X_j)\) and
\(Y_j=\nabla F(X_j)\cdot h_j\), differentiation under the line
integral gives
\[
 \partial_{h_j}\log Z_j(X_{j-1})
 =-\int_\R
   \bigl(\nabla F(X_{j-1}+ta_j)\cdot h_j\bigr)
   \frac{\varphi(X_{j-1}+ta_j)}{Z_j(X_{j-1})}\,dt
 =-\E[Y_j\mid\mathcal F_{j-1}].
\]
Differentiating the logarithm of the joint density at
\(\theta=0\) therefore gives
\[
 \partial_{(0,c)}\log p_\delta(X_0,\xi)
 =-\sum_{j=1}^n\bigl(Y_j-\E[Y_j\mid\mathcal F_{j-1}]\bigr).
\]
Each \(Y_j\) is square integrable by
the linear growth of \(\nabla F\) and the Gaussian tails of the
common marginal. Each centered summand has mean zero given
\(\mathcal F_{j-1}\), with respect to which all earlier
summands are measurable. Hence they are orthogonal in \(L^2\).

We use a one-dimensional variance inequality for a density
proportional to \(e^{-W}\) on \(\R\). Suppose that \(W'\) is
locally absolutely continuous and \(W''\ge\lambda>0\) almost
everywhere. Then \(\Var(f)\le\lambda^{-1}\E|f'|^2\) for locally
absolutely continuous \(f\) of finite second moment. In fact,
integrating the curvature bound shows that \(W'\) increases
strictly and tends to \(\pm\infty\) as \(x\to\pm\infty\).
Writing \(m\) for its unique zero, we obtain
\(W'(x)\ge\lambda(x-m)\) for \(x\ge m\). Bound the variance
by \(\E|f-f(m)|^2\), and, for \(x\ge m\), use
\(|f(x)-f(m)|^2\le(x-m)\int_m^x|f'(t)|^2\,dt\).
Integrating and interchanging the integrals gives the estimate
on this half-line because
\[
 \int_t^\infty(x-m)e^{-W(x)}\,dx
 \le \lambda^{-1}\int_t^\infty W'(x)e^{-W(x)}\,dx
 =\lambda^{-1}e^{-W(t)} \qquad(t\ge m).
\]
Reflection gives the estimate on the other half-line.

On the line \(x=b+ta_j\), the potential \(W(t)=F(b+ta_j)\)
has Lipschitz derivative and satisfies
\(W''(t)\ge\lambda\sum_r a_{rj}^2=\lambda\) almost everywhere.
The function \(f(t)=\nabla F(b+ta_j)\cdot h_j\) is also
Lipschitz. Its derivative is \(\sum_r a_{rj}h_{jr}V_\delta''(x_r)\)
almost everywhere, where \(h_{jr}\) is coordinate \(r\) of \(h_j\).
Each nonconstant coordinate crosses the joins of \(V_\delta\) at
most twice, and every constant coordinate contributes zero to
both derivative calculations.
Apply the variance inequality in the conditional law of \(X_j\)
given \(\mathcal F_{j-1}\), and then average over the past.
In the resulting expectation, the coordinates of \(X_j\) are
independent with density \(\phi_\delta\).
Writing \(\mu_1=\E_{\phi_\delta}V_\delta''\) and
\(\mu_2=\E_{\phi_\delta}(V_\delta'')^2\), the unconditional mean
square of this derivative is
\[
 \mu_1^2(a_j^*h_j)^2+(\mu_2-\mu_1^2)\sum_r a_{rj}^2h_{jr}^2
 \le 4\lambda^2 h_j^* M_j h_j .
\]
Here \(\mu_1^2\le\mu_2\) by Cauchy--Schwarz and
\(\mu_2<4\lambda^2\) by \eqref{eq:curvature}. The directional
Fisher information therefore satisfies
\begin{equation}
 \mathcal I_{p_\delta}(0,c):=
 \E\big[(\partial_{(0,c)}\log p_\delta)^2\big]
 =\sum_j\E[\Var(Y_j\mid\mathcal F_{j-1})]
 \le 4\lambda\sum_j h_j^*M_j h_j .
 \label{eq:fisher}
\end{equation}

\emph{Translation and conditioning.}
Let \(\Law(p)\) denote the probability law with density \(p\).
For a continuously differentiable probability density \(p\),
integrating the derivative along each segment from \(x-v\) to \(x\)
and using translation invariance of Lebesgue measure gives
\(\int|p(x)-p(x-v)|\,dx\le\int|\partial_v p|\). On \(\{p=0\}\)
the derivative vanishes by nonnegativity. Cauchy--Schwarz yields
\begin{equation}
 \TV(\Law(p),\Law(p)+v)
 \le \tfrac12\int|\partial_v p|
 \le \tfrac12\left(\int_{p>0}(\partial_v\log p)^2p\right)^{1/2}.
 \label{eq:tv-fisher}
\end{equation}
Write \(P_\delta=\Law(p_\delta)\). By \eqref{eq:fisher} and
\eqref{eq:tv-fisher}, for every \(c\) the distance from \(P_\delta\)
to \(P_\delta+(0,c)\) is at most
\((\pi/B)(\sum_j h_j^*M_jh_j)^{1/2}\).
Each coordinate of each \(X_j\) has density \(\phi_\delta\).
The union bound gives
\[
 P_\delta(A^c)\le d(n+1)\int_{|x|>B}\phi_\delta(x)\,dx .
\]
Choose \(\delta\) so that the right-hand side is less than
\(\min(\eta/2,1/2)\). This choice is independent of \(c\).
Let \(P=P_\delta(\,\cdot\mid A)\), with density
\(p_\delta\ind_A/P_\delta(A)\).
The half-\(L^1\) formula gives \(\TV(P,P_\delta)=P_\delta(A^c)\).
By the triangle inequality and translation invariance of total
variation, for every \(v=(0,c)\) we have
\[
 \TV(P,P+v)\le \TV(P_\delta,P_\delta+v)+2P_\delta(A^c).
\]
This proves \eqref{eq:path-tv}. The density is even because
both \(p_\delta\) and \(A\) are symmetric under negation.
The set \(A\) is closed, and on \(A\) we have
\(\|x_0\|_\infty\le B\) and
\(|s_j|=\|x_j-x_{j-1}\|\le2B\sqrt d\), using \(\|a_j\|=1\).
Thus \(A\) is compact.
\end{proof}

\section{Rounding the path to signs}\label{sec:rounding}

\subsection{Triangular rounding}

\begin{lemma}[Triangular rounding with auxiliary variables]
\label{lem:triangular}
Let \(P\) have a compactly supported probability density on
\(\R^n\times\R^n\times\R^d\), with coordinates \(x=(u,z,y)\)
and mean zero. For \(v_i=(e_i,0,0)\), suppose
\(\TV(P,P+5v_i)\le1/5\) for every \(i\).
Let \(N\) be strictly lower triangular and suppose
\(\|Nu+z\|_\infty\le1/4\) on the support of \(P\).
Then the convex hull of that support contains a point
\((u_*,0,0)\) with \((I+N)u_*\in\{-1,1\}^n\).
\end{lemma}

\begin{proof}
We adapt Hollom's triangular rounding proof
\cite[Lemma~3.2]{HollomSimultaneous}, which uses the splitting
argument of Karingula and Lovett \cite[Section~3]{KaringulaLovett}.
All translations below keep \(z\) and \(y\) fixed.

\emph{Forward splits.}
Put \(a=5/2\). For a Borel density \(f(x,b)\) with previously adjoined bits
\(b\), let \(S_i f\) be the density obtained by adjoining a bit \(b_i\)
with the two values
\begin{align*}
 (S_i f)(x,b,0)&=\tfrac12\max\{f(x+av_i,b),f(x-av_i,b)\},\\
 (S_i f)(x,b,1)&=\tfrac12\min\{f(x+av_i,b),f(x-av_i,b)\}.
\end{align*}
Densities are taken with respect to Lebesgue measure on the vector
coordinates and counting measure on the bits. Summing over \(b_i\)
gives the average of the two translates. This preserves total mass,
the vector mean, and the marginal law of the existing bits.
Integrating over \(b_i=1\) gives
\[
 \PP(b_i=1)=\tfrac12\bigl(1-\TV(\Law(f),\Law(f)+5v_i)\bigr),
\]
since the integral of the minimum of two probability densities is
one minus their total variation distance and \(2a=5\).
For densities \(f,g\) on the same space, order preservation gives
\(S_i(\min\{f,g\})\le\min\{S_i f,S_i g\}\) pointwise.
Integrating and using mass preservation shows that the overlap
cannot decrease. Since \(S_i\) also commutes with translations
in the vector coordinates, it contracts the distance between a law
and any such translate.

Set \(Q_{n+1}=P\) and let \(Q_i\) be the law after the splits
at \(n,n-1,\ldots,i\), carrying bits \(b_i,\ldots,b_n\).
By contraction and the hypothesis on \(P\),
\(Q_i(b_i=1)\ge2/5\). Subsequent splits preserve this bit
marginal, so \(Q_1(b_i=1)\ge2/5\) for every \(i\).
The vector mean under \(Q_1\) is zero.

\emph{Reverse steps.}
Start with \(R_1=Q_1\). At step \(i\), we have a law \(R_i\ll Q_i\)
and will produce \(R_{i+1}\ll Q_{i+1}\). If \((x,b,b_i)\) has
positive \(Q_i\)-density, at least one of \((x\pm av_i,b)\)
has positive \(Q_{i+1}\)-density. If \(b_i=1\), both do.
For \(b_i=0\), move the point to the plus choice when available
and to the minus choice otherwise. For \(b_i=1\), move a common
fraction \(\theta\in[0,1]\) of each point's mass to the plus
choice and the rest to the minus choice. Discard \(b_i\) and
keep all other bits. Each portion has a density after translation
and is carried by the set where the \(Q_{i+1}\)-density is
positive, which gives \(R_{i+1}\ll Q_{i+1}\).

All earlier reverse steps left \(b_i\) intact. Thus
\(\beta_i=R_i(b_i=1)=Q_1(b_i=1)\ge2/5\).
The displacement of the mean of \(u_i\) is affine in \(\theta\)
with slope \(2a\beta_i\). As \(\theta\) varies over \([0,1]\),
the attainable displacements form a closed interval in \([-a,a]\)
of length at least \(2\).

Let \(m=\E_{R_i}u\). We have \(m_i=0\) because the mean of
\(u_i\) under \(Q_1\) is zero and earlier reverse steps changed
only \(u_1,\ldots,u_{i-1}\). Also \(z,y\) still have mean zero.
The vector marginal of \(Q_i\) is an average of translates of
\(P\) in the directions \(v_i,\ldots,v_n\), by the formula for
summing out each new bit. Every such shift leaves \((Nu)_i+z_i\)
fixed by strict lower triangularity. Hence
\(|(Nu)_i+z_i|\le1/4\) under \(Q_i\) and, by absolute continuity,
under \(R_i\). Taking expectations gives \(|(Nm)_i|\le1/4\).

The two target displacements are \(-(Nm)_i\pm1\).
They lie in \([-a,a]\), with a gap of \(2\) between them and
gaps of at most \(7/4\) to the endpoints of \([-a,a]\).
Every closed subinterval of \([-a,a]\) of length at least \(2\)
therefore contains a target. Choose \(\theta\) accordingly.
Only the mean of \(u_i\) changes, so the new mean satisfies the
\(i\)-th sign equation. Later steps change only coordinates with
index greater than \(i\) and preserve that equation by lower triangularity.
At the end \(R_{n+1}\ll P\), so the final law is carried by the
original compact support. Its mean \((u_*,0,0)\) belongs to the
convex hull of that support, which is compact in finite dimension,
and satisfies all the sign equations.
\end{proof}

\subsection{Proof of the prefix bound}\label{sec:conclusion}

Use the order and the matrix \(L=I+N\) of Lemma~\ref{lem:energy}.
Draw \((X_0,s)\) from the law \(P\) in Lemma~\ref{lem:path-law}
with \(B=10^9\) and \(\eta=1/100\).
Let \(q=(q_1,\ldots,q_n)\) be independent of \((X_0,s)\), with
independent coordinates of density \(g(x)=r^{-1}\cos^2(\pi x/(2r))\)
on \([-r,r]\), where \(r=1/4\), and \(g=0\) elsewhere.
For this density in a Fisher-information estimate for the cube,
see \cite[Section~1.6]{SmirnovVershynin}.
The squared cosine integrates to \(r\), and both \(g\) and \(g'\)
vanish at the endpoints, so \(g\) is a continuously differentiable
probability density. Under \(g\), the logarithmic derivative
\(-(\pi/r)\tan(\pi x/(2r))\) has mean zero because \(\int g'=0\).
Its second moment is \(\pi^2/r^2\), since the squared sine also
integrates to \(r\) on \([-r,r]\). By independence, the squared
directional log derivative of the product density has expectation
\((\pi/r)^2\|v\|^2\) for \(v\in\R^n\). Thus, by
\eqref{eq:tv-fisher}, translation by \(v\) changes the law of \(q\)
in total variation by at most \(\pi\|v\|/(2r)\).

Let \(\mathcal P\) be the joint law of \((X_0,s,q)\).
Taking a product with a common factor preserves total variation
by the half-\(L^1\) formula. Apply the triangle inequality by
shifting the path and \(q\) separately, then use
\eqref{eq:path-tv} with \(c=5Le_i\), the bound for \(q\) with
\(v=5Ne_i\), and \eqref{eq:energy}. This gives
\begin{equation}
 \TV\bigl(\mathcal P,\mathcal P+5(0,Le_i,Ne_i)\bigr)
 \le \frac{5\pi}{B}\sqrt{2\cdot10^{13}}+\frac1{100}
      +\frac{5\pi}{2r}\sqrt{10^{-6}}
 <\tfrac15 .
 \label{eq:joint-tv}
\end{equation}
Indeed, \(\pi^2<10\) bounds the squares of the first and last
terms by \(1/200\) and \(1/1000\), respectively. The sum is
less than \(0.071+0.010+0.032=0.113<1/5\).

\begin{samepage}
Set \(u=L^{-1}s\), \(z=q-Nu\), and \(y=X_0\).
The inverse is \((X_0,s,q)=(y,Lu,Nu+z)\), where \(L\) is invertible
because it is unit lower triangular. The new law has an even,
compactly supported density and thus has mean zero. Total variation
is invariant under this change of variables, and the shift in
\eqref{eq:joint-tv} becomes \(5(e_i,0,0)\). On the new support,
\[
 \|Nu+z\|_\infty\le\tfrac14,\qquad
 \|y+H_j(Lu)\|_\infty\le B\quad(0\le j\le n).
\]
\(Nu+z=q\) gives the first inequality, and the path law gives the
second. Apply Lemma~\ref{lem:triangular} to get a point
\((u_*,0,0)\) in the convex hull of this support with
\(\varepsilon=Lu_*\in\{-1,1\}^n\).
The path constraints hold throughout the convex hull because
each is the inverse image of a cube under a linear map. Thus
\(\|H_j(\varepsilon)\|_\infty\le B=10^9\) for every \(j\).
The projection described in Section~\ref{sec:introduction}
gives the same bound for the original columns. This proves
Theorem~\ref{thm:main}.
\end{samepage}


\begin{thebibliography}{99}

\bibitem{AdenAli}
I.~Aden-Ali,
\emph{Optimal online discrepancy minimization in linear time},
\href{https://arxiv.org/abs/2607.04388}{arXiv:2607.04388} (2026).

\bibitem{AkbasSra}
E.~Akbas and S.~Sra,
\emph{Tighter bounds on Koml\'os discrepancy: existence and algorithmic results},
\href{https://arxiv.org/abs/2609.27172v2}{arXiv:2609.27172v2} (2026).

\bibitem{AltschulerTikhomirov}
D.~J. Altschuler and K.~Tikhomirov,
\emph{Online Beck--Fiala down to logarithmic sparsity},
\href{https://arxiv.org/abs/2607.14238v2}{arXiv:2607.14238v2} (2026).

\bibitem{AnandChen}
E.~Anand and P.~Chen,
\emph{The Koml\'os problem in matrix-multiplication time},
\href{https://arxiv.org/abs/2610.20995v1}{arXiv:2610.20995v1} (2026).

\bibitem{BanaszczykGaussian}
W.~Banaszczyk,
\emph{Balancing vectors and Gaussian measures of \(n\)-dimensional convex bodies},
Random Structures Algorithms \textbf{12} (1998), no.~4, 351--360.

\bibitem{Banaszczyk}
W.~Banaszczyk,
\emph{On series of signed vectors and their rearrangements},
Random Structures Algorithms \textbf{40} (2012), no.~3, 301--316.
\href{https://doi.org/10.1002/rsa.20373}{doi:10.1002/rsa.20373}.

\bibitem{GramSchmidt}
N.~Bansal, D.~Dadush, S.~Garg, and S.~Lovett,
\emph{The Gram--Schmidt walk: a cure for the Banaszczyk blues},
Theory Comput. \textbf{15} (2019), no.~21, 1--27.
\href{https://doi.org/10.4086/toc.2019.v015a021}{doi:10.4086/toc.2019.v015a021}.

\bibitem{BansalJiang}
N.~Bansal and H.~Jiang,
\emph{Decoupling via affine spectral-independence: Beck--Fiala and
Koml\'os bounds beyond Banaszczyk},
Proc. 58th Annual ACM Symposium on Theory of Computing (STOC 2026),
432--442. \href{https://doi.org/10.1145/3798129.3800762}{doi:10.1145/3798129.3800762}.
Preprint \href{https://arxiv.org/abs/2508.03961v2}{arXiv:2508.03961v2}.

\bibitem{PrefixDiscrepancy}
N.~Bansal, H.~Jiang, R.~Meka, S.~Singla, and M.~Sinha,
\emph{Prefix discrepancy, smoothed analysis, and combinatorial vector balancing},
Proc. 13th Innovations in Theoretical Computer Science Conference
(ITCS 2022), LIPIcs \textbf{215}, 13:1--13:22.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2022.13}{doi:10.4230/LIPIcs.ITCS.2022.13}.
Full version \href{https://arxiv.org/abs/2111.07049}{arXiv:2111.07049}.

\bibitem{BeckFiala}
J.~Beck and T.~Fiala,
\emph{“Integer-making” theorems},
Discrete Appl. Math. \textbf{3} (1981), no.~1, 1--8.
\href{https://doi.org/10.1016/0166-218X(81)90022-6}{doi:10.1016/0166-218X(81)90022-6}.

\bibitem{Bownik}
M.~Bownik,
\emph{Selector form of Weaver's conjecture and frame sparsification},
Proc. Lond. Math. Soc. \textbf{133} (2026), no.~5, e70235.
\href{https://doi.org/10.1112/plms.70235}{doi:10.1112/plms.70235}.
Preprint \href{https://arxiv.org/abs/2405.18235v2}{arXiv:2405.18235v2}.

\bibitem{DuttaJhaJiang}
K.~Dutta, A.~V. Jha, and H.~Jiang,
\emph{Near-optimal constructive bounds for \(\ell_2\) prefix
discrepancy and Steinitz problems via affine spectral independence},
\href{https://arxiv.org/abs/2604.13355v1}{arXiv:2604.13355v1} (2026).

\bibitem{Ercan}
E.~Ercan,
\emph{A \((\log n)^{1/4}\) bound for the Koml\'os problem},
\href{https://arxiv.org/abs/2609.08885}{arXiv:2609.08885} (2026).

\bibitem{ErcanConvexOrder}
E.~Ercan,
\emph{Vector balancing in convex order},
\href{https://arxiv.org/abs/2609.38228v1}{arXiv:2609.38228v1} (2026).

\bibitem{GrinbergSevastyanov}
V.~S. Grinberg and S.~V. Sevast'yanov,
\emph{Value of the Steinitz constant},
Funct. Anal. Appl. \textbf{14} (1980), no.~2, 125--126.
\href{https://www.mathnet.ru/eng/faa1805}{Math-Net.Ru}.

\bibitem{GuoFangLu}
S.~Guo, E.~X. Fang, and J.~Lu,
\emph{Vector balancing via directional total variation},
\href{https://arxiv.org/abs/2609.11189}{arXiv:2609.11189} (2026).

\bibitem{GuoFangLuAlgorithm}
S.~Guo, E.~X. Fang, and J.~Lu,
\emph{Vector balancing in polynomial time},
\href{https://arxiv.org/abs/2609.23540v2}{arXiv:2609.23540v2} (2026).

\bibitem{Hmadi}
A.~Hmadi,
\emph{Online balancing of vectors with small coordinates},
\href{https://arxiv.org/abs/2608.12490}{arXiv:2608.12490} (2026).

\bibitem{Hollom}
L.~Hollom,
\emph{Proving the Koml\'os conjecture slowly},
\href{https://arxiv.org/abs/2611.03427v1}{arXiv:2611.03427v1} (2026).

\bibitem{HollomSimultaneous}
L.~Hollom,
\emph{Simultaneous Euclidean Sign-Sequence and Koml\'os Bounds},
\href{https://hexagonmath.org/pdf/2612.00337v1}{Hexagon 2612.00337v1} (2026).

\bibitem{KaringulaLovett}
S.~R.~Karingula and S.~Lovett,
\emph{An elementary proof of the Koml\'os conjecture},
\href{https://arxiv.org/abs/2609.20979v2}{arXiv:2609.20979v2} (2026).

\bibitem{Kintali}
S.~Kintali,
\emph{On the fixed-order strong Koml\'os conjecture},
manuscript, September 15, 2026.
\url{https://shivakintali.github.io/papers/StrongKomlos.pdf}.

\bibitem{KulkarniReisRothvoss}
J.~Kulkarni, V.~Reis, and T.~Rothvoss,
\emph{Optimal online discrepancy minimization},
Proc. 56th Annual ACM Symposium on Theory of Computing (STOC 2024),
1832--1840.\newline
\href{https://doi.org/10.1145/3618260.3649720}{doi:10.1145/3618260.3649720}.
Preprint \href{https://arxiv.org/abs/2308.01406}{arXiv:2308.01406}.

\bibitem{Kunisky}
D.~Kunisky,
\emph{The discrepancy of unsatisfiable matrices and a lower bound
for the Koml\'os conjecture constant},
SIAM J. Discrete Math. \textbf{37} (2023), no.~2, 586--603.
\href{https://doi.org/10.1137/22M149819X}{doi:10.1137/22M149819X}.

\bibitem{LiFastSigning}
X.~Li,
\emph{Fast spectral signing for vector balancing},
\href{https://arxiv.org/abs/2609.30044v1}{arXiv:2609.30044v1} (2026).

\bibitem{NilesWeedSadovskyShkrob}
J.~Niles-Weed, S.~Sadovsky, and J.~Shkrob,
\emph{An optimal constant for vector balancing with permutations},
\href{https://arxiv.org/abs/2610.02127v1}{arXiv:2610.02127v1} (2026).

\bibitem{EuclideanSteinitz}
OpenAI,
\emph{The Euclidean Steinitz--Bergstr\"om theorem},
\href{https://github.com/openai/math/tree/main/preprints/The-Euclidean-Steinitz-Bergstrom-theorem-September-24-2026}{preprint},
September 24, 2026.

\bibitem{SmirnovVershynin}
G.~Smirnov and R.~Vershynin,
\emph{Discrepancy and Fisher information},
\href{https://arxiv.org/abs/2605.13107}{arXiv:2605.13107} (2026).

\bibitem{SpencerMaxNorm}
J.~Spencer,
\emph{Balancing vectors in the max norm},
Combinatorica \textbf{6} (1986), no.~1, 55--65.
\href{https://doi.org/10.1007/BF02579409}{doi:10.1007/BF02579409}.

\end{thebibliography}
\end{document}